\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\makeatletter
\newwrite\spbmap
\immediate\openout\spbmap=spb-lmex10.cmap
\immediate\write\spbmap{\@percentchar!PS-Adobe-3.0 Resource-CMap}
\immediate\write\spbmap{
/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /LMEX10-Parentheses def
/CMapType 2 def
1 begincodespacerange
<00> <FF>
endcodespacerange
4 beginbfrange
<00> <01> <0028>
<10> <11> <0028>
<12> <13> <0028>
<20> <21> <0028>
endbfrange
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\immediate\closeout\spbmap
\makeatother
\AtBeginDocument{}

\hypersetup{pdftitle={Vector Packing and Sparse Prefix Balancing},pdfauthor={Yair Lavi}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{packing}{Theorem P}
\newtheorem*{sparse}{Theorem S}
\newtheorem*{restricted}{Theorem S\(_0\)}
\title{Vector Packing and Sparse Prefix Balancing}
\author{Yair Lavi}
\date{17 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that the author's vector packing theorem is equivalent
to a sharp sparse perturbation bound for signed and permuted partial sums.
In fact, the full vector packing theorem follows already from the sparse
perturbation bound restricted to constant baseline rows with at most one
edited coordinate per row.
\end{abstract}

\section{Introduction}\label{sec:1}

For a positive integer \(n\), write \([n]=\{1,\ldots,n\}\), and let \(S_n\)
be the group of permutations of \([n]\). For \(x\in\mathbb R^n\) and
\(\sigma\in S_n\), use the convention
\((\sigma x)_j=x_{\sigma^{-1}(j)}\), and put
\(\|x\|_\infty=\max_{j\in[n]}|x_j|\).

For \(q\ge1\), let \(v=(v_1,\ldots,v_q)\) be a finite list of rows in the cube
\([-1,1]^n\). A \emph{play} chooses a sign \(\varepsilon_i\in\{-1,1\}\) and a
permutation \(\sigma_i\in S_n\) for each row. Its \emph{prefix cost} is
\begin{equation}\label{eq:1.1}
 \max_{1\le k\le q}
 \left\|\sum_{i=1}^k\varepsilon_i\sigma_i v_i\right\|_\infty .
\end{equation}
Write \(P(v)\) for the minimum of \eqref{eq:1.1} over all plays. This is a minimum
over a finite set. The order of the rows is prescribed and cannot be
changed. All choices may use the entire input list; this is the meaning of
\emph{offline} throughout the paper. Each sign applies to the whole row.

Niles-Weed, Sadovsky and Shkrob
\cite[Theorem~9,~Lemma~10,~and~the~proof~of~Theorem~2]{NSS26} give an online
construction with prefix cost at most \(3-2/n\) for cube rows. Their
Remark 3 gives examples requiring cost at least \(2\) in every dimension
\(n\ge2\).

We study how the prefix optimum changes when entries within constant
portions of baseline rows are edited. Each row has a width: a number of
reserved output positions sufficient to guarantee room for its edits under
any baseline permutation. If \(r\) times the largest width is at most
\(n\), we can reserve disjoint sets of positions for \(r\) bins.
Placing each row's edits in its bin's reserved set preserves the baseline
signs and permuted rows. The increase in prefix cost is bounded by the
largest bin load, where each row contributes its largest absolute edit
magnitude. The vector packing theorem \cite[Theorem~1.1]{LAVI26} supplies an
assignment with load at most the capacity of an auxiliary family of rank
\(r\) whose norms dominate those magnitudes.

We prove that the resulting capacity bound is equivalent to the full vector
packing theorem. The full vector packing theorem follows already from the
restricted bound for constant baseline rows with at most one edited coordinate
per row. For each admissible input, this restricted bound asserts the existence
of a play meeting the bound, with signs and permutations chosen jointly using
the entire list. A prescribed sequence forces the signs of every sufficiently
good play up to simultaneous reversal. After normalizing the opening sign
to \(+\), its partial sums record bin loads. We then recover a
partition valid for every norm and extend the conclusion from finite
families to arbitrary label sets.

Theorem~\ref{stmt:2.1} states the equivalence precisely. Section~\ref{sec:3} proves the elementary
placement estimate and obtains the capacity bound from vector packing.
Sections~\ref{sec:4} and~\ref{sec:5} derive the full packing theorem from the restricted prefix
bound; Proposition~\ref{stmt:5.1} isolates the passage from finite families and one norm
to the full packing theorem. Section~\ref{sec:6} gives the exact optimum for the encoding
sequence, verifies sharpness of the coefficient of capacity and the width
condition, and derives a complexity consequence.
The packing theorem itself is used as a cited result.

\section{Three equivalent theorems}\label{sec:2}

\noindent\textbf{Common setting.} Throughout this section we fix a scalar field
\(\mathbb F\in\{\mathbb R,\mathbb C\}\) and use the following conventions.
For a labeled family \(u=(u_i)_{i\in I}\) of vectors over \(\mathbb F\), let
\[
 E=\operatorname{span}_{\mathbb F}\{u_i:i\in I\},
 \qquad r=\dim_{\mathbb F}E.
\]
Labels are distinct even when their vectors coincide. For a norm \(N\) on
\(E\), define its \emph{capacity} on this family by
\begin{equation}\label{eq:2.1}
 M_N(u)=
 \sup_{\substack{H\subseteq I\ {\rm finite}\\
                 \alpha_i\in\mathbb F,\ |\alpha_i|\le1}}
 N\!\left(\sum_{i\in H}\alpha_i u_i\right).
\end{equation}
This quantity is also the weak \(\ell_1\) norm of the family; see
\cite[\S1.1]{LAVI26}. A sum of nonnegative numbers over an arbitrary label set
means the supremum of its finite subsums. For finite \(I\) and positive
\(r\), the capacity is finite and positive: the triangle inequality bounds
it by \(\sum_iN(u_i)\), and choosing one nonzero vector bounds it from below.

Theorems~P, S and S\(_0\) all assume this common setting. Each theorem
quantifies separately over all families \(u\) and other data satisfying
its hypotheses.

\begin{packing}[{vector packing; \cite[Theorem~1.1]{LAVI26}}]
In the common
setting of Section~\ref{sec:2}, let \(u=(u_i)_{i\in I}\) be a family over
\(\mathbb F\) with arbitrary label set \(I\). Suppose
\(1\le r<\infty\) and \eqref{eq:2.1} is finite for one norm on \(E\). There is a
partition \(I=G_1\sqcup\cdots\sqcup G_r\) into nonempty sets such that
\begin{equation}\label{eq:2.2}
 \sum_{i\in G_a}N(u_i)\le M_N(u)
 \qquad(1\le a\le r)
\end{equation}
for every norm \(N\) on \(E\), with this same partition. The family has
only countably many nonzero vectors, and their norms are summable.
Finiteness of the capacity for every norm follows from equivalence of
norms on a finite-dimensional space.
\end{packing}

To state Theorem~S, consider two finite lists
\(b=(b_1,\ldots,b_q)\) and \(v=(v_1,\ldots,v_q)\) in \([-1,1]^n\).
The rows \(b_i\) are the \emph{baseline rows}. Call row \(i\) \emph{changed} when
\(v_i\ne b_i\). For each changed row, choose \(D_i\subseteq[n]\), on
which \(b_i\) is constant, and \(T_i\subseteq D_i\) containing every
coordinate where \(v_i\) and \(b_i\) differ. Put \(m_i=|D_i|\) and
\(t_i=|T_i|\), so \(1\le t_i\le m_i\). Set
\begin{equation}\label{eq:2.3}
 w_i=n-m_i+t_i
 \quad\hbox{for changed rows},\qquad
 w_i=0\quad\hbox{when }v_i=b_i.
\end{equation}
For a changed row \(i\), any \(w_i\) output positions contain at least
\(t_i\) positions of \(\sigma(D_i)\), whatever the permutation
\(\sigma\). This provides enough destinations for the edits while
preserving the permuted baseline row. Only the selected set \(D_i\)
matters; it need not contain every occurrence of its value~in~\(b_i\).

The auxiliary vectors are additional data and may lie in a different
vector space from the rows. Their norms bound the edit magnitudes; their
rank and capacity enter the resulting estimate.

\begin{sparse}[{sparse prefix bound}]
For any lists \(b,v\) and choices
\(D_i,T_i\) as above, suppose \(P(b)\le B\), where \(B\ge0\). Let
\(u=(u_1,\ldots,u_q)\) be an auxiliary family in the common setting of
Section~\ref{sec:2} with \(I=[q]\). Suppose its span \(E\) over \(\mathbb F\) has
dimension \(r\ge1\), and let \(N\) be a norm on \(E\). If
\begin{equation}\label{eq:2.4}
 \|v_i-b_i\|_\infty\le N(u_i)\quad(1\le i\le q),
 \qquad r\max_iw_i\le n,
\end{equation}
then
\begin{equation}\label{eq:2.5}
 P(v)\le B+M_N(u).
\end{equation}
The conclusion permits new signs and new permutations. It gives one
play for the specified norm.
\end{sparse}

For example, take
\[
 b_1=b_2=(\tfrac12,\tfrac12,\tfrac12,0),\qquad
 v_1=v_2=(\tfrac34,\tfrac12,\tfrac12,0).
\]
The baseline has \(P(b)=1/2\), using signs \(+,-\). Choose
\(D_i=\{1,2,3\}\) and \(T_i=\{1\}\), so \(w_i=4-3+1=2\).
The auxiliary vectors \(u_1=(1/4,0)\) and \(u_2=(0,1/4)\), in the
maximum norm on \(\mathbb F^2\), have rank two and capacity \(1/4\).
Thus \(r\max_iw_i=4=n\), and Theorem~S gives \(P(v)\le3/4\).
Equality follows from the first row.

\begin{restricted}[{restricted sparse prefix bound}]
Let \(n,q\ge1\),
and let \(b=(b_1,\ldots,b_q)\) and \(v=(v_1,\ldots,v_q)\) be lists
in \([-1,1]^n\). Suppose every \(b_i\) is constant across its coordinates,
\(P(b)\le1/2\), and each \(v_i\) differs from \(b_i\) in at most one
coordinate. Let \(u=(u_1,\ldots,u_q)\) be an auxiliary family in the
common setting of Section~\ref{sec:2} with \(I=[q]\). Suppose its span \(E\) over
\(\mathbb F\) has dimension \(r=n\), and let \(N\) be a norm on \(E\). If
\begin{equation}\label{eq:2.6}
 M_N(u)=\tfrac14,\qquad
 \|v_i-b_i\|_\infty\le N(u_i)\quad(1\le i\le q),
\end{equation}
then \(P(v)\le3/4\).
\end{restricted}

For changed rows, choose \(D_i=[n]\) and let \(T_i\) consist of the
edited coordinate. Then \(w_i=1\), so the width condition of Theorem~S
holds automatically with \(r=n\). The rows in Theorems~S and S\(_0\)
are real, even when their auxiliary vectors are complex. The coefficients
in \eqref{eq:2.1} and the dimension \(r\) always use the selected field
\(\mathbb F\).

\begin{theorem}[{equivalence}]\label{stmt:2.1}
For each of the fields \(\mathbb R\)
and \(\mathbb C\), Theorems~P, S and S\(_0\) are equivalent.
\end{theorem}

The equivalence is established by the explicit reductions
\[
 \mathrm P\Longrightarrow\mathrm S\Longrightarrow\mathrm S_0
 \Longrightarrow\mathrm P
\]
in \S\S\ref{sec:3}--\ref{sec:5}, each using its starting statement and elementary arguments.

Theorem~P is already established in \cite[Theorem~1.1]{LAVI26}. Consequently,
Theorem~\ref{stmt:2.1} proves Theorems~S and S\(_0\) as well.

The deduction of Theorem~S from Theorem~P uses only finite families.
Although Theorem~S\(_0\) concerns only finite lists, it implies Theorem~P
for arbitrary label sets, with one partition valid for every norm.

\section{From a partition to a prefix bound}\label{sec:3}

For integers \(m,s\ge1\) and nonnegative numbers
\(a=(a_1,\ldots,a_m)\), define the minimum maximum load of \(s\) bins by
\begin{equation}\label{eq:3.1}
 L_s(a)=\min_{f:[m]\to[s]}
          \max_{j\in[s]}\sum_{\{i:f(i)=j\}}a_i.
\end{equation}
Empty bins are allowed, and the item sizes need not be at most one.

The placement argument reserves a separate set of output coordinates for
the edits associated with each group. A sufficiently large set contains
enough copies of the designated repeated value in every relevant baseline
row. Reordering those equal copies leaves the baseline play unchanged.

\begin{proposition}[{placement bound}]\label{stmt:3.1}\samepage
Under the baseline and edit-set
assumptions of Section~\ref{sec:2}, put \(\delta_i=\|v_i-b_i\|_\infty\). Let
\(G_1,\ldots,G_s\) be disjoint groups covering \([q]\), with empty
groups allowed, and define
\begin{equation}\label{eq:3.2}
 h_a=\max_{i\in G_a}w_i\quad(G_a\ne\varnothing),\qquad
 h_a=0\quad(G_a=\varnothing).
\end{equation}
If \(\sum_{a=1}^s h_a\le n\), then
\begin{equation}\label{eq:3.3}
 P(v)\le P(b)+\max_{1\le a\le s}\sum_{i\in G_a}\delta_i.
\end{equation}
\end{proposition}

\begin{proof}
Fix a play on \(b\) of cost \(P(b)\). For each \(a\), choose
a set \(Q_a\subseteq[n]\) of size \(h_a\), with the sets \(Q_a\)
pairwise disjoint. The assumed sum of widths permits this choice.
An empty group or a group containing only unchanged rows has
\(Q_a=\varnothing\).

Let \(i\in G_a\) be a changed row. Under its baseline permutation
\(\sigma_i\), the selected equal entries occupy \(\sigma_i(D_i)\).
At most \(n-m_i\) positions of \(Q_a\) lie outside this set. Hence
\begin{equation}\label{eq:3.4}
 |Q_a\cap\sigma_i(D_i)|
 \ge |Q_a|-(n-m_i)
 \ge w_i-(n-m_i)=t_i.
\end{equation}
Choose a permutation \(\pi_i\) fixing \([n]\smallsetminus D_i\) pointwise
and satisfying
\[
 \pi_i(T_i)\subseteq D_i\cap\sigma_i^{-1}(Q_a),
\]
and put \(\tau_i=\sigma_i\circ\pi_i\). The preceding intersection
bound guarantees that such a permutation exists. Since \(b_i\) is constant
on \(D_i\), we have \(\pi_i b_i=b_i\), and hence
\(\tau_i b_i=\sigma_i b_i\). Keep the baseline sign
\(\varepsilon_i\). For an unchanged row, set \(\tau_i=\sigma_i\).

The error row \(e_i=\varepsilon_i\tau_i(v_i-b_i)\) is supported in
\(Q_a\) when \(i\in G_a\), and \(\|e_i\|_\infty=\delta_i\).
A coordinate \(j\) belongs to at most one of the sets \(Q_a\).
If \(j\in Q_a\), every prefix satisfies
\begin{equation}\label{eq:3.5}
 \left|\sum_{i=1}^k(e_i)_j\right|
 \le\sum_{\substack{i\le k\\i\in G_a}}\delta_i
 \le\sum_{i\in G_a}\delta_i.
\end{equation}
Outside their union the error is zero. Adding the baseline partial sums
proves \eqref{eq:3.3}.
\end{proof}

\begin{corollary}[{elementary sparse bound \(S'\)}]\label{stmt:3.2}
Under the same baseline
and edit-set assumptions, for every integer \(s\ge1\) satisfying
\(s\max_iw_i\le n\),
\begin{equation}\label{eq:3.6}
 P(v)\le P(b)+L_s(\delta_1,\ldots,\delta_q).
\end{equation}
\end{corollary}

\begin{proof}
Choose an assignment attaining \(L_s(\delta)\). Its groups
satisfy \(\sum_a h_a\le s\max_iw_i\le n\). Apply Proposition~\ref{stmt:3.1}.
\end{proof}

\begin{corollary}\label{stmt:3.3}
Theorem~P implies Theorem~S.
\end{corollary}

\begin{proof}
Apply Theorem~P to the finite auxiliary family. Its partition
and the domination of the edit magnitudes give
\begin{equation}\label{eq:3.7}
 L_r(\delta)\le L_r\bigl(N(u_1),\ldots,N(u_q)\bigr)\le M_N(u).
\end{equation}
Corollary~\ref{stmt:3.2} and \(P(b)\le B\) now prove \eqref{eq:2.5}.
\end{proof}

Assume \(P(b)\le B\). Fix an auxiliary family of rank \(r\ge1\)
satisfying the width condition, and suppose \(u_i\ne0\) whenever
\(\delta_i>0\). The partition in Theorem~P and the placement of the edits in
Proposition~\ref{stmt:3.1} can be chosen
independently of the norm. Consequently, a single play has prefix cost at
most
\begin{equation}\label{eq:3.8}
 B+\inf_{N\in\mathcal A}M_N(u),
\end{equation}
where \(\mathcal A\) is the set of norms on the auxiliary span
satisfying \(N(u_i)\ge\delta_i\) for every \(i\). This set is nonempty
because a sufficiently large positive multiple of any norm on the auxiliary
span dominates all the edit magnitudes. Indeed, the same partition has
group load at most \(M_N(u)\) for each such norm. Starting from any fixed
optimal baseline play, the construction preserves its signs and permuted
baseline rows and produces a single play satisfying the bound for every
\(N\in\mathcal A\).
Theorem~S immediately gives Theorem~S\(_0\) by restriction.
Section~\ref{sec:5} derives Theorem~P from this restricted bound, allowing the play
to depend on the specified norm.

The elementary bound also describes the best capacity obtainable by
choosing auxiliary data. For a nonzero list \(\delta\) and an integer
\(s\ge1\),
\begin{equation}\label{eq:3.9}
 \min_{\substack{u,N:\ 1\le\operatorname{rank}u\le s\\
                         N(u_i)\ge\delta_i\ (1\le i\le q)}}
 M_N(u)=L_s(\delta).
\end{equation}
Here \(u\) ranges over finite families of \(q\) vectors over the fixed
field, its rank is the dimension of its span, and \(N\) ranges over norms
on that span. If \(r'=\operatorname{rank}u\le s\), Theorem~P gives
a packing into \(r'\) groups with \(\delta\)-loads at most \(M_N(u)\).
Thus \(L_s(\delta)\le M_N(u)\), proving the lower bound. To attain this bound,
take an optimal assignment \(g:[q]\to[s]\) and set
\(u_i=\delta_i f_{g(i)}\), where \(f_1,\ldots,f_s\) are the coordinate
vectors of \(\mathbb F^s\), with the maximum norm restricted to the span.
Each \(N(u_i)=\delta_i\), the rank lies between one and \(s\), and the
capacity is exactly the largest bin load, \(L_s(\delta)\). Indeed, each
coordinate sum is bounded by its bin load, and choosing all coefficients
equal to one attains the largest load. This proves \eqref{eq:3.9}, including
attainment of the minimum. Under \(s\max_iw_i\le n\), optimizing
Theorem~S over these auxiliary data therefore recovers \eqref{eq:3.6} exactly.
For \(\delta=0\), simply \(v=b\). For the general characterization of
attainable normalized norm profiles under a dimension bound, see
\cite[Theorem~4.1]{LAVI26}.

\section{A prescribed sequence that forces the signs}\label{sec:4}

Let \(m,n\ge1\), let \(a_1,\ldots,a_m\in[0,1]\), and use the bin
load \(L_n(a)\) defined in \eqref{eq:3.1}. Write \(\mathbf1\in\mathbb R^n\)
for the row whose entries are all one, and \(e_j\in\mathbb R^n\)
for the \(j\)-th coordinate vector. For \(0<d\le1/4\), consider the
following fixed list of \(2m+1\) cube rows, in the specified dimension \(n\):
\begin{equation}\label{eq:4.1}
 W_d(a)=
 \bigl(\tfrac12\mathbf1,\,
       \mathbf1-da_1e_1,\mathbf1,\,
       \ldots,\,
       \mathbf1-da_me_1,\mathbf1\bigr).
\end{equation}

In any play of cost at most \(3/4\), once the opening sign is normalized
to \(+\), the first row in every pair must be subtracted and the second
added. Only the location of the edited entry remains free.

\begin{lemma}\label{stmt:4.1}
For \(1/2\le R\le3/4\),
\begin{equation}\label{eq:4.2}
 P(W_d(a))\le R
 \quad\Longleftrightarrow\quad
 \tfrac12+dL_n(a)\le R.
\end{equation}
\end{lemma}

\begin{proof}
Suppose a play has cost at most \(R\). Reversing all its signs
does not change its cost, so assume the opening sign is positive.
We prove inductively that just before every pair the state \(x\) lies
in \([1/2,R]^n\). This holds after the opening row.

Every entry of the first row in a pair is at least \(1-d\ge3/4\).
Adding any permutation of that row would give every coordinate at least
\(1/2+3/4=5/4>R\). Its sign must therefore be negative. Let \(j_i\)
be the output position of coordinate \(1\) under the permutation chosen
for this row. The state after this row is
\begin{equation}\label{eq:4.3}
 y=x-\mathbf1+da_i e_{j_i}.
\end{equation}
Since \(x\in[1/2,R]^n\), every coordinate of \(y\) lies between
\(-1/2\) and \(R-(1-d)\le0\). Subtracting the next all-ones row
would give every coordinate at most \(-1\), again violating the bound.
The all-ones row must be added. The state after the pair is therefore
\begin{equation}\label{eq:4.4}
 x+da_i e_{j_i}.
\end{equation}
It is coordinatewise at least \(1/2\), and the assumed cost bound
makes it at most \(R\). This completes the induction.

After the first \(k\) pairs the state is exactly
\begin{equation}\label{eq:4.5}
 \tfrac12\mathbf1+d\sum_{i=1}^k a_i e_{j_i}.
\end{equation}
Taking \(k=m\) gives an assignment of the items to bins with maximum
load at most \((R-1/2)/d\), proving the forward implication.

Conversely, take an assignment attaining \eqref{eq:3.1} and use the destinations
it prescribes, with a positive opening sign and the signs \(-,+\)
on every pair. Nonnegative loads grow monotonically, so \eqref{eq:4.5} lies
in \([1/2,R]^n\) at every completed pair. The intermediate state
\eqref{eq:4.3} lies in \([-1/2,0]^n\), by the same bounds used above.
All partial sums consequently have sup norm at most \(R\).
\end{proof}

Intermediate prefixes are essential. In dimension one,
\[
 W_{1/4}(1,1)=(1/2,\,3/4,\,1,\,3/4,\,1).
\]
The signs \(+,-,+,+,-\) give partial sums
\[
 1/2,\quad -1/4,\quad 3/4,\quad 3/2,\quad 1/2.
\]
The opening state and both completed-pair states have absolute value at
most \(3/4\), but the intervening prefix reaches \(3/2\). In fact,
Lemma~\ref{stmt:4.1} excludes every play of cost at most \(3/4\), since
\(L_1(1,1)=2\).

In particular, \(d=1/4\) and \(R=3/4\) turn the existence of a good play
into exactly the feasibility of placing the \(a_i\) in \(n\) bins
of load at most one. The endpoints in Lemma~\ref{stmt:4.1} are included,
and the argument also covers \(n=1\) and items of size zero.

\section{Recovering the full partition theorem}\label{sec:5}

We derive Theorem~P from Theorem~S\(_0\). We first obtain a packing for
one finite family in one specified norm. A new norm then combines the
requirements of all norms. Finally, a diagonal subsequence passes to
infinite label sets without losing that simultaneous conclusion.

\subsection{A finite family and one norm}\label{sec:5.1}

Let \(u_1,\ldots,u_m\) span dimension \(r\ge1\), and fix a norm \(N\)
on their span. Put \(M=M_N(u)>0\) and
\begin{equation}\label{eq:5.1}
 a_i=\frac{N(u_i)}{M}\in[0,1],\qquad n=r.
\end{equation}
The upper bound \(a_i\le1\) follows by selecting just \(u_i\)
in \eqref{eq:2.1}. Apply the construction \eqref{eq:4.1} with \(d=1/4\).
Its baseline list is
\begin{equation}\label{eq:5.2}
 b=\bigl(\tfrac12\mathbf1,\mathbf1,\mathbf1,\ldots,
                         \mathbf1,\mathbf1\bigr).
\end{equation}
The opening sign \(+\) and pair signs \(-,+\) give baseline states
alternating between \(\tfrac12\mathbf1\) and
\(-\tfrac12\mathbf1\). Thus \(P(b)=1/2\), with equality forced
by the first row.

Attach to this row list the auxiliary family
\begin{equation}\label{eq:5.3}
 \widetilde u=
 \left(0,\frac{u_1}{4M},0,\ldots,\frac{u_m}{4M},0\right).
\end{equation}
The opening row and the second row of each pair receive zero vectors;
the first row of pair \(i\) receives \(u_i/(4M)\). This family has
\(\dim_{\mathbb F}\operatorname{span}(\widetilde u)=r\) and
\(M_N(\widetilde u)=1/4\). The magnitude of the edit in the first row
of pair \(i\) is
\begin{equation}\label{eq:5.4}
 \frac{a_i}{4}=\frac{N(u_i)}{4M}=N(\widetilde u_{2i}).
\end{equation}
Each nonzero edit changes one coordinate of a constant row;
items of size zero produce unchanged rows. All rows remain in \([-1,1]^r\).
Every hypothesis of Theorem~S\(_0\) is therefore satisfied.

Its conclusion is \(P(W_{1/4}(a))\le3/4\). Lemma~\ref{stmt:4.1} gives
\(L_r(a)\le1\). Multiplying each bin load by \(M\) yields
a partition into at most \(r\) nonempty groups, each of \(N\)-load
at most \(M\). There are at least \(r\) nonzero labels because the
span has dimension \(r\). If fewer than \(r\) groups are occupied,
split groups until exactly \(r\) are nonempty. Splitting can only
decrease their nonnegative loads.

The remaining extension is a statement purely about packing.

\begin{proposition}[{finite-family reduction}]\label{stmt:5.1}
For each field
\(\mathbb F\in\{\mathbb R,\mathbb C\}\), Theorem~P is equivalent
to the following statement: for every finite family \(u_1,\ldots,u_m\)
whose span has dimension \(r\ge1\), and every norm \(N\) on that span,
there is a partition into \(r\) nonempty groups satisfying
\[
 \sum_{i\in G_a}N(u_i)\le M_N(u)\qquad(1\le a\le r).
\]
Here the partition is allowed to depend on \(N\).
\end{proposition}

\begin{proof}
Theorem~P gives the finite statement by restriction. Conversely,
assume the finite statement. Sections~\ref{sec:5.2} and~\ref{sec:5.3} establish the full
conclusion of Theorem~P from that assumption.

\subsection{One partition for every norm}\label{sec:5.2}

For a finite family \(u_1,\ldots,u_m\) spanning \(E\) of dimension
\(r\ge1\), define
\begin{equation}\label{eq:5.5}
 N_*(x)=\min\left\{\max_{1\le i\le m}|\beta_i|:
                  x=\sum_{i=1}^m\beta_i u_i\right\}
 \qquad(x\in E).
\end{equation}
The formula is finite because the family spans \(E\). The minimum is
attained: a minimizing sequence of coefficient vectors is bounded and
has a convergent subsequence whose limit still represents \(x\).
Homogeneity and the triangle inequality follow by scaling and adding
coefficient representations. If \(N_*(x)=0\), its minimizing representation
has all coefficients zero, so \(x=0\). Thus \(N_*\) is a norm over
\(\mathbb F\), the quotient norm induced by \(\ell_\infty^m\).
Its unit ball is exactly
\begin{equation}\label{eq:5.6}
 Z=\left\{\sum_{i=1}^m\alpha_i u_i:|\alpha_i|\le1\right\}.
\end{equation}
Since \(E\ne\{0\}\), the supremum of \(N_*\) over its unit ball is
one. Consequently
\begin{equation}\label{eq:5.7}
 M_{N_*}(u)=1.
\end{equation}
For any norm \(N\) on \(E\), the definition of capacity applied to a
minimizing representation in \eqref{eq:5.5}~gives
\begin{equation}\label{eq:5.8}
 N(x)\le M_N(u)N_*(x)\qquad(x\in E).
\end{equation}
For \(x\ne0\), divide its coefficients by their maximum modulus to
obtain this inequality; for \(x=0\), it is immediate.

Apply the finite statement of Proposition~\ref{stmt:5.1} once, using \(N_*\).
It supplies exactly \(r\) nonempty groups with
\(\sum_{i\in G_a}N_*(u_i)\le1\). For every norm \(N\), \eqref{eq:5.8} yields
\begin{equation}\label{eq:5.9}
 \sum_{i\in G_a}N(u_i)
 \le M_N(u)\sum_{i\in G_a}N_*(u_i)\le M_N(u).
\end{equation}
This is one partition valid for all norms. Its construction uses only
the finite statement and elementary properties of norms.

\subsection{Arbitrary label sets}\label{sec:5.3}

Now let \(u=(u_i)_{i\in I}\) have finite-dimensional span \(E\) of
dimension \(r\ge1\), and suppose \(M_{N_0}(u)=M_0<\infty\)
for one norm \(N_0\).
For any finite subset \(H\subseteq I\), let \(r_H\le r\) be the
dimension of its span. If \(r_H=0\), all its vectors are zero.
Otherwise the finite statement, applied with the restriction of \(N_0\)
to that span, gives
\begin{equation}\label{eq:5.10}
 \sum_{i\in H}N_0(u_i)
 \le r_H M_{N_0}(u|_H)\le rM_0.
\end{equation}
This is the classical dimension bound for sums of vector norms; see
\cite[\S3.1]{LAVI26} for its relation to absolutely summing norms and references.
Here we derive it from the finite-family packing statement.
Taking the supremum over finite \(H\) proves summability.
For each integer \(h\ge1\), only finitely many labels can satisfy
\(N_0(u_i)\ge1/h\), by \eqref{eq:5.10}. Their union contains every nonzero
label, so the support \(\{i\in I:u_i\ne0\}\) is at most countable.
Equivalence of norms on \(E\) also implies finite capacity and summability
for every other norm.

If the nonzero support is finite, Section~\ref{sec:5.2} gives the desired
partition, and zero labels can be inserted arbitrarily. Otherwise
enumerate the nonzero labels as \(i_1,i_2,\ldots\). For each
integer \(K\ge1\), apply Section~\ref{sec:5.2} to the first \(K\) vectors,
on their own span. Label its groups with colors from \([r]\),
leaving unused colors if that span has dimension less than \(r\).
The resulting coloring is valid for every norm on this finite span.

There are only finitely many possible colors for \(i_1\), so pass
to an infinite subsequence of values of \(K\) on which that color
is constant. Next make the color of \(i_2\) constant on a further
infinite subsequence, and continue. At step \(j\), discard the finitely
many \(K<j\). These consistent choices define
a limiting color \(c(i_j)\in[r]\) for each nonzero label.
For every \(L\), there are arbitrarily large \(K\) whose chosen finite
coloring agrees with \(c\) on \(i_1,\ldots,i_L\).

Fix any norm \(N\) on \(E\), a color \(a\), and \(L\).
Choose \(K\ge L\) realizing these first \(L\) colors, and restrict
\(N\) to the span of the first \(K\) vectors. The property of that
finite coloring gives
\begin{equation}\label{eq:5.11}
 \sum_{\substack{j\le L\\c(i_j)=a}}N(u_{i_j})
 \le M_N(u|_{\{i_1,\ldots,i_K\}})
 \le M_N(u).
\end{equation}
Taking the supremum over \(L\) proves \eqref{eq:2.2}. The subsequences were
chosen using only colors, not the norm, so this conclusion holds
for every norm with the same limiting groups.

Insert all zero labels arbitrarily. Discard empty groups, and
if necessary split occupied groups to obtain exactly \(r\)
nonempty groups. At least \(r\) nonzero labels exist, and splitting
preserves \eqref{eq:2.2} for every norm. This proves Theorem~P and completes
the proof of Proposition~\ref{stmt:5.1}.
\end{proof}

Section~\ref{sec:5.1} establishes the finite statement from Theorem~S\(_0\).
Proposition~\ref{stmt:5.1} therefore gives Theorem~S\(_0\) \(\Longrightarrow\)
Theorem~P. Together with Section~\ref{sec:3}, this proves Theorem~\ref{stmt:2.1}.

\section{Exact encoding, sharpness, and complexity}\label{sec:6}

The same sequence gives an equality of optimization values after a
scale change. It also shows why neither the coefficient of capacity
nor the uniform width condition can be improved, and transfers
computational hardness from bin loads to prefix balancing.

\begin{corollary}[{exact optimum}]\label{stmt:6.1}
For \(a_1,\ldots,a_m\in[0,1]\)
and \(m,n\ge1\),
\begin{equation}\label{eq:6.1}
 P\!\left(W_{1/(4m)}(a)\right)
   =\tfrac12+\frac{L_n(a)}{4m}.
\end{equation}
\end{corollary}

\begin{proof}
Since \(L_n(a)\le\sum_i a_i\le m\), the right side
belongs to \([1/2,3/4]\). Lemma~\ref{stmt:4.1} constructs a play with this
cost. For the lower bound, the optimal cost is at least \(1/2\) by the
opening row and is at most \(3/4\) by that construction.
Applying Lemma~\ref{stmt:4.1} at the optimal cost shows that it is at least the
right side of \eqref{eq:6.1}.
\end{proof}

\begin{proposition}[{sharp coefficient and width}]\label{stmt:6.2}
The coefficient
one multiplying \(M_N(u)\) in \eqref{eq:2.5} is sharp. For every \(r,n\ge1\)
and \(1\le t\le n\) with \(rt>n\), there exist constant baseline
rows, exactly \(t\) edits per changed row, and an auxiliary family
of rank \(r\), such that
\begin{equation}\label{eq:6.2}
 P(b)=\tfrac12,\qquad M_N(u)=\tfrac14,\qquad
 \|v_i-b_i\|_\infty\le N(u_i)\quad\hbox{for every }i,
\end{equation}
but \(P(v)>3/4\). Thus \(rt\le n\) is the exact threshold for a
uniform sufficient condition in this setting.
\end{proposition}

\begin{proof}
Let \(f_1,\ldots,f_r\) be the coordinate vectors of
\(\mathbb F^r\), with norm \(N(z)=\max_a|z_a|\).
Give the first row of pair \(i\) the auxiliary vector \(f_i/4\)
and all other rows the zero vector. This auxiliary family has rank
\(r\) and capacity \(1/4\).

First take \(n=r\), \(t=1\), and all \(r\) items equal to one
in \eqref{eq:4.1}, with \(d=1/4\). Their minimum maximum load is one,
so Lemma~\ref{stmt:4.1} gives \(P(W_{1/4}(1,\ldots,1))=3/4\).
The baseline cost is \(1/2\). Hence replacing \(B+M_N(u)\) by
\(B+cM_N(u)\) with any \(c<1\) would fail.

For general \(n\) and \(t\), replace the first row in each of
these \(r\) pairs by an all-ones row with \(1/4\) subtracted in
\(t\) distinct coordinates. Its error has sup norm \(1/4\),
which is dominated by the norm of the corresponding auxiliary vector. All rows
still lie in the cube. The baseline is unchanged and has cost
\(1/2\), while \eqref{eq:2.3} gives \(w_i=t\) in the changed rows.

The sign argument of Lemma~\ref{stmt:4.1} applies without change: every
edited row has entries at least \(3/4\), so any play of cost
at most \(3/4\), after reversing all signs if necessary to make the opening
sign positive, must use the pair signs \(-,+\). Pair \(i\) then increases the state
by \(1/4\) on some set \(Q_i\) of \(t\) distinct coordinates.
The final coordinates equal \(1/2\) plus \(1/4\) times their
numbers of occurrences among these sets. The bound \(3/4\)
holds exactly when the sets \(Q_i\) are pairwise disjoint.
Such sets exist exactly when \(rt\le n\).
If they exist, the same alternating play controls the
intermediate states as in Lemma~\ref{stmt:4.1}; if they do not, no play
has the required cost.
\end{proof}

The quantity \(L_n(a)\) is the minimum makespan when jobs of lengths
\(a_i\) are assigned to \(n\) identical machines: a machine's completion
time is the sum of the lengths assigned to it. The encoding gives the
following complexity consequence.

\begin{corollary}[{computational complexity}]\label{stmt:6.3}
Given rational rows
\(v_1,\ldots,v_q\in[-1,1]^n\) and a rational threshold \(R\), all
encoded in binary, deciding whether \(P(v)\le R\) is NP-complete,
even for \(n=2\) and the fixed threshold \(R=5/8\).
When \(n\) is part of the input, it is strongly NP-complete: hardness
persists at \(R=3/4\) when the entries share a common denominator
bounded polynomially in \(q+n\).
\end{corollary}

\begin{proof}
A certificate specifies the sign and coordinate permutation of
each row. All prefix inequalities can be checked in polynomial time using
exact rational arithmetic, so the problem is in NP.

For hardness in dimension two, reduce from PARTITION
\cite[\S3.1.5,~Theorem~3.5]{GJ79}. Given positive
integer weights \(w_1,\ldots,w_m\), put \(A=\sum_iw_i\) and
\(a_i=w_i/A\). In dimension \(n=2\), Lemma~\ref{stmt:4.1} gives
\begin{equation}\label{eq:6.3}
 P(W_{1/4}(a))\le\tfrac58
 \quad\Longleftrightarrow\quad L_2(a)\le\tfrac12.
\end{equation}
Because \(\sum_i a_i=1\), the right side is exactly the existence of
two groups of equal total weight. The constructed rational rows have
polynomial encoding length.

For strong hardness, use 3-PARTITION
\cite[\S4.2,~Theorem~4.4]{GJ79}: given \(3k\) positive
integers \(w_i\) with \(B/4<w_i<B/2\) and \(\sum_iw_i=kB\),
decide whether they split into \(k\) triples of sum \(B\).
Set \(a_i=w_i/B\) and use dimension \(n=k\). Lemma~\ref{stmt:4.1} gives
\begin{equation}\label{eq:6.4}
 P(W_{1/4}(a))\le\tfrac34
 \quad\Longleftrightarrow\quad L_k(a)\le1.
\end{equation}
The total item size is \(k\), so every bin in such a packing has load
one. The bounds \(1/4<a_i<1/2\) force every bin to contain exactly
three items. Thus the right side is precisely 3-PARTITION feasibility.
This problem remains NP-complete when \(B\) is polynomially bounded
in \(k\). The constructed instance has \(q=6k+1\), \(n=k\), and
common denominator \(4B\); it therefore proves the stated strong
hardness. Both reductions preserve the prescribed row order of \eqref{eq:4.1}.
\end{proof}

Corollary~\ref{stmt:6.3} takes only the ordered rows and the threshold as input.
In Section~\ref{sec:5.1}, the deduction of a finite-family packing from Theorem~S\(_0\)
uses the auxiliary family \eqref{eq:5.3} as additional data. This family has rank \(n\),
although all unpermuted edits in \eqref{eq:4.1} are supported in the first
coordinate. The equivalence in Theorem~\ref{stmt:2.1} concerns offline control of every prefix.
It provides neither an online rule nor an improved bound for unrestricted
cube rows.

\section*{Acknowledgments}

The proofs in this paper were developed by OpenAI's GPT models (Sol and Astra) and Anthropic's Claude Fable models under the author's guidance. The author has reviewed the resulting proof arguments. The author takes full responsibility for the contents of this paper.


\begin{thebibliography}{LAVI26}
\small

\bibitem[LAVI26]{LAVI26}
Yair Lavi, \emph{Vector Packing and Sharp Bounds for Matrices of
Bounded Rank}, arXiv:2612.02539v1, posted 1 December 2026.
\href{https://arxiv.org/abs/2612.02539v1}{Public preprint}.

\bibitem[NSS26]{NSS26}
Jonathan Niles-Weed, Shay Sadovsky and Jacob Shkrob,
\emph{An optimal constant for vector balancing with permutations},
arXiv:2610.02127v1, posted 1 October 2026.
\href{https://arxiv.org/abs/2610.02127v1}{Public preprint}.

\bibitem[GJ79]{GJ79}
M. R. Garey and D. S. Johnson, \emph{Computers and Intractability:
A Guide to the Theory of NP-Completeness}, W. H. Freeman, 1979.

\end{thebibliography}
\end{document}